\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={An explicit rate for the critical one-arm probability of Bernoulli percolation},pdfauthor={Yan Ru Pei},pdfkeywords={critical percolation, one-arm probability, finite-size criterion, continuity of the phase transition, renormalization, gluing inequality}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}

\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\lr}{\leftrightarrow}
\newcommand{\nlr}{\mathrel{\not\leftrightarrow}}
\newcommand{\lrin}[1]{\xleftrightarrow{\,#1\,}}
\newcommand{\Lam}{\Lambda}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\lstar}{\log^{*}}
\newcommand{\paperdoi}{10.5281/zenodo.24263987}
\newcommand{\companiondoi}{10.5281/zenodo.24263989}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{An explicit rate for the critical one-arm probability\\ of Bernoulli percolation}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/\paperdoi}{doi:\paperdoi}}

\begin{document}
\maketitle

\begin{abstract}
Let $\pi(n)$ be the probability that, in critical Bernoulli percolation on $\Z^d$, the origin is
joined by an open path to the boundary of the box $[-n,n]^d$. That $\pi(n)\to0$, that is, that
there is no infinite cluster at the critical point, was recently proved for bond and site
percolation in every dimension $d\ge3$, by arguments that proceed by contradiction and give no
rate. We prove that for bond and site percolation in every dimension $d\ge3$,
\[
\pi(n)\le(1-c_0)^{\lfloor(\lstar n+2-j_1)/3\rfloor},
\]
with explicit constants $c_0=c_0(d)>0$ and $j_1=j_1(d)$, where $j_1=5$ for $3\le d\le10$; thus
$\pi(n)\le\exp(-c\lstar n)$ for some $c=c(d)>0$ and all large $n$. This is new for bond percolation
in $3\le d\le10$ and for site percolation below the lace-expansion range; for bond percolation in
$d\ge11$, $\pi(n)\asymp n^{-2}$ is known. We also obtain an explicit modulus of continuity of the
percolation density at $p_c$ and a tail bound for the critical cluster. The proof reads a recent
renormalization proof on $\Z^3$ as a finite-size criterion: an explicit event in a finite box, if it
has probability close to one at $p$, forces percolation at some $q<p$. At $p_c$ the event must
therefore fail with a fixed probability, and its failures in disjoint annuli are independent. The
scales of the criterion grow doubly exponentially, hence the $\lstar$ rate. We show that this is the
limit of the method, locate the two steps responsible, both in the extension estimate, and state
what would give $(\log n)^{-c}$ or a polynomial bound.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The critical one-arm probability}\label{sec:problem}

In Bernoulli bond (respectively site) percolation on $\Z^d$, each nearest-neighbour edge
(respectively each vertex) is open with probability $p\in[0,1]$, independently of the others; we
write $\Pp_p$ for the law. In site percolation an open path must have all its vertices open,
endpoints included. Let $\theta(p)=\Pp_p(0\lr\infty)$ be the probability that the origin lies in
an infinite open cluster, and $p_c=\inf\{p:\theta(p)>0\}$; bond and site percolation have
different critical points, and everything below applies to each model separately. With
$\Lam_n=[-n,n]^d\cap\Z^d$ and $\partial\Lam_n=\{x:\norm{x}_\infty=n\}$, the \emph{critical one-arm
probability} is
\[
\pi(n)=\Pp_{p_c}(0\lr\partial\Lam_n).
\]
It is nonincreasing in $n$ and tends to $\theta(p_c)$. The conjecture that there is no infinite
cluster at criticality, $\theta(p_c)=0$~\cite{Grimmett1999,DuminilCopin2018}, is therefore the
statement $\pi(n)\to0$, and the natural quantitative question is how fast. It is expected that
$\pi(n)=n^{-1/\rho+o(1)}$ for an exponent $\rho=\rho(d)>0$
(see~\cite[Chapter~9]{Grimmett1999} and~\cite[\S1]{KozmaNachmias2009}).

In two dimensions, $\theta(p_c)=0$ was proved by Harris and Kesten~\cite{Harris1960,Kesten1980} for
bond percolation and by Russo~\cite[Theorem~2(b)]{Russo1981} for site percolation, and Russo--Seymour--Welsh
theory gives a polynomial bound on $\pi(n)$ (see~\cite{Grimmett1999}). In high dimensions the lace
expansion gives mean-field behaviour~\cite{HaraSlade1990,FitznerHofstad2017}. Kozma and Nachmias
proved that $\pi(n)$ decays like $n^{-2}$ when the critical two-point function is of order
$|x|^{2-d}$~\cite{KozmaNachmias2009}, which Fitzner and van der Hofstad established for bond
percolation in every $d\ge11$~\cite{FitznerHofstad2017}. For site percolation the lace expansion
applies in sufficiently high dimension~\cite{HeydenreichMatzke2020}.

In the remaining dimensions, Kozma and Nitzan~\cite{KozmaNitzan2024} reduced $\theta(p_c)=0$ to a
correlation inequality for independent percolation on finite graphs, the \emph{gluing inequality}
(their Conjecture~1; the reduction uses a weaker form, their Conjecture~3). The gluing inequality
has since been proved in several forms~\cite{Leder2026,OpenAIZ3,BlancRenaudie2026,Gouere2026}.
With the reduction of~\cite{KozmaNitzan2024}, these proofs settle $\theta(p_c)=0$ for bond
percolation in every dimension; a complete formal proof is~\cite{Leder2026}. For site percolation,
\cite{OpenAIZ3} gives a self-contained proof on $\Z^3$ (for bond percolation too),
\cite{Site26} proves $\theta(p_c)=0$ on $\Z^d$ for every $d\ge3$, and~\cite{PeiSite} extends the
site result to large classes of quasi-transitive graphs, including all those of polynomial growth.
These proofs argue by contradiction:
from $\theta(p_c)>0$ they produce an infinite cluster below $p_c$. The scale at which the
renormalization starts is chosen through the $0$--$1$ law and a limit, so they give no bound on
$\pi(n)$, on $\theta(p)$ for $p$ slightly above $p_c$, or on the size of the critical cluster.

\subsection{Main results}\label{sec:main}

We write $\ln$ for the natural logarithm, $\ln^{(j)}$ and $\exp^{(j)}$ for its $j$-fold iterate and
the $j$-fold iterated exponential ($\ln^{(0)}x=\exp^{(0)}x=x$), and
\[
\lstar x=\min\{j\ge0:\ln^{(j)}x\le1\}.
\]
A \emph{bit} is an edge in bond percolation and a vertex in site percolation. Let $M(m)$ be the
number of bits internal to $\Lam_m$ (edges with both endpoints in $\Lam_m$, or vertices of
$\Lam_m$):
\[
M(m)=d\cdot2m(2m+1)^{d-1}\ \text{(bond)},\qquad M(m)=(2m+1)^d\ \text{(site)},
\]
and let $N_d=d\,2^d$.

\begin{theorem}[explicit rate at $p_c$]\label{thm:main}
Let $d\ge3$ and consider bond or site percolation on $\Z^d$. There are explicit constants
$c_0=c_0(d)>0$ and $j_1=j_1(d)\in\N$ and an explicit increasing sequence of integers
$1=m_0<m_1<m_2<\cdots$, all defined in Section~\ref{sec:constants}, such that for every $N\ge1$,
\begin{equation}\label{eq:main}
\pi(N)\le(1-c_0(d))^{k(N)},\qquad k(N)\ge\Bigl\lfloor\frac{\lstar N+2-j_1(d)}{3}\Bigr\rfloor,
\end{equation}
where $k(N)=\max\{k\ge0:m_k\le N\}$; for instance $c_0(3)=2^{24}\cdot10^{-936}\approx1.68\cdot10^{-929}$.
Moreover $j_1(d)=5$ for $3\le d\le10$ in both models, so that for these dimensions
\begin{equation}\label{eq:main-low}
\pi(N)\le(1-c_0(d))^{\lfloor(\lstar N-3)/3\rfloor}\le\exp\Bigl(-c_0(d)\Bigl\lfloor\frac{\lstar N-3}{3}\Bigr\rfloor\Bigr)\qquad\text{whenever }\lstar N\ge3.
\end{equation}
\end{theorem}

The constants come from the finite-size criterion of Section~\ref{sec:criterion}: $c_0(d)$ is its
margin, $m_{i+1}$ is its outer radius $10r(m_i)$ at scale $m_i$ (plus one for sites), and $r(m)$
grows like $\exp(\exp(\Theta(m^d)))$; Section~\ref{sec:ideas} explains this growth. For general
$d$, $j_1(d)$ is an explicit integer; for example $j_1(20)=j_1(50)=6$ in both models.
The bound~\eqref{eq:main} says that $\pi(N)\le\exp(-c\lstar N)$ for every
$c<c_0(d)/3$ and all large $N$.

\begin{corollary}[modulus of continuity of $\theta$ at $p_c$]\label{cor:modulus}
For every $p\in(p_c,1]$ and $n\ge1$,
\[
\theta(p)\le(1-c_0(d))^{k(n)}+M(n)(p-p_c).
\]
Hence, for $0<\varepsilon\le e^{-16d^2}$,
\[
\theta(p_c+\varepsilon)\le(1-c_0(d))^{\lfloor(\lstar(1/\varepsilon)+1-j_1(d))/3\rfloor}+d\,3^d\sqrt\varepsilon .
\]
\end{corollary}

\begin{corollary}[cluster-size tail at $p_c$]\label{cor:tail}
Let $C_0$ be the open cluster of the origin. For $n\ge3^d$,
\[
\Pp_{p_c}(|C_0|\ge n)\le\pi\bigl(\lfloor(n^{1/d}-1)/2\rfloor\bigr)\le(1-c_0(d))^{k(\lfloor(n^{1/d}-1)/2\rfloor)} .
\]
\end{corollary}

\begin{remark}[size of the constants]\label{rem:constants}
The constants are astronomically weak and we have not tried to optimize them. For $d=3$ the
bound~\eqref{eq:main-low} is nontrivial only when $\lstar N\ge6$, that is, for
$N>\exp^{(5)}(1)\approx e^{e^{3.8\cdot10^6}}$, while the bound $\pi(N)\le(1-c_0)^{k(N)}$
of~\eqref{eq:main} is nontrivial from $N\ge m_1\approx2^{3.1\cdot10^{78}}$ (bond percolation). The
point of
Theorem~\ref{thm:main} is the explicit form of the rate, not its numerical value; in
Section~\ref{sec:ceiling} we show that the type $\exp(-\Theta(\lstar N))$ is exactly what the method
gives.
\end{remark}

\subsection{Scope and relation to earlier work}\label{sec:scope}

To our knowledge no explicit rate for $\pi(n)$ was previously known for bond percolation in
dimensions $3\le d\le10$, or for site percolation below the dimensions where the lace expansion
applies~\cite{HeydenreichMatzke2020}. For bond percolation in $d\ge11$ the two-point function bound
of~\cite{FitznerHofstad2017} together with~\cite{KozmaNachmias2009} gives the far stronger
$\pi(n)\asymp n^{-2}$, and Theorem~\ref{thm:main} adds nothing there; it is stated for all $d\ge3$
only because the proof is uniform in $d$.

Theorem~\ref{thm:main} reproves $\theta(p_c)=0$, with a rate, for bond and site percolation in every
\mbox{$d\ge3$}~\cite{KozmaNitzan2024,Leder2026,OpenAIZ3,Site26,PeiSite}, using one input from that work:
the failure comparison of~\cite[Corollary~2.3]{OpenAIZ3} (Theorem~\ref{thm:failure} below), a form of
the gluing inequality of Kozma and Nitzan, now proved (Section~\ref{sec:problem}). This input is the
hard ingredient, and we use it as stated. The proof does not use Kozma and Nitzan's reduction
theorem, a $0$--$1$ law, uniqueness of the infinite cluster or the Burton--Keane argument; at
$p=p_c$ it uses only the definition of $p_c$.

The same finite-size-criterion framework can be adapted to other models whose proof of continuity follows
the architecture of~\cite{OpenAIZ3}. In the companion paper~\cite{PeiBoolean} it gives an explicit
rate of the same type for the Poisson Boolean model with fixed radius. The long-range model
of~\cite{Pei2026LR}, whose proof follows the same architecture, is not treated here.

\subsection{Idea of the proof}\label{sec:ideas}

\begin{figure}[tp]
\centering
\newcommand*{\rmloc}[1]{\\[1pt]{\color{black!70}#1}}%
\begin{NoHyper}%
\begin{tikzpicture}[
  x=1cm, y=1cm, font=\footnotesize,
  execute at begin node={\thickmuskip=5mu\medmuskip=4mu\relax},
  >={Stealth[length=1.8mm,width=1.3mm]},
  thmlook/.style={fill=black!80, draw=black, line width=0.8pt},
  ourslook/.style={rounded corners=1.3mm, fill=black!16, draw=black, line width=0.6pt},
  knownlook/.style={fill=white, draw=black, line width=0.5pt},
  redolook/.style={fill=white, draw=black, line width=0.5pt,
    path picture={\draw[black, line width=0.5pt]
      ([shift={(1.8pt,1.8pt)}]path picture bounding box.south west) rectangle
      ([shift={(-1.8pt,-1.8pt)}]path picture bounding box.north east);}},
  toollook/.style={rounded rectangle, fill=black!9, draw=black, line width=0.6pt},
  box/.style={rectangle, align=center, text width=3.1cm, inner xsep=1.2pt, inner ysep=3.5pt,
    minimum height=1.25cm},
  thm/.style={box, thmlook, text=white, font=\footnotesize\bfseries},
  ours/.style={box, ourslook},
  known/.style={box, knownlook},
  redo/.style={box, redolook, text width=2.95cm, inner xsep=2.8pt, inner ysep=4.5pt},
  tool/.style={toollook, align=center, inner sep=3pt, minimum height=0.6cm},
  sw/.style={rectangle, minimum width=0.55cm, minimum height=0.34cm, inner sep=0pt},
  lg/.style={anchor=west, inner sep=2pt, text height=1.6ex, text depth=0.3ex},
  use/.style={->, line width=0.5pt, draw=black!80},
  band/.style={->, line width=0.9pt, draw=black!45},
  col/.style={rounded corners=2.5mm, fill=black!3, draw=black!30, line width=0.5pt},
]
\draw[col] (0.10,0.95) rectangle (11.60,-7.75);
\draw[col] (11.90,0.95) rectangle (16.45,-1.05);
\node[thm, text width=8.2cm] (T1) at (5.85,0) {Theorem~\ref{thm:main}\\ $\pi(N)\le(1-c_0)^{k(N)}$, $k(N)\ge\lfloor(\lstar N+2-j_1)/3\rfloor$};
\node[thm, text width=4.0cm] (T2) at (14.175,0) {Corollaries~\ref{cor:modulus}, \ref{cor:tail}\\ modulus of $\theta$;\\ cluster tail};
\node[ours]  (F) at (2.00,-2.35) {Finite-size criterion:\\ $\theta(q)>0$ for some $q<p$\rmloc{here Prop.~\ref{prop:fsc}}};
\node[redo]  (C) at (5.85,-2.35) {Annulus converter\\ at $p_c$\rmloc{\cite[\S3.8]{NewmanTassionWu2015}; Lem.~\ref{lem:converter}}};
\node[redo]  (P) at (9.70,-2.35) {Explicit bounds\\ $p_-\le p_c\le p_+$\rmloc{\cite[Lem.~3.2]{OpenAIZ3}; Lem.~\ref{lem:pc-bounds}}};
\node[redo]  (Tr) at (2.00,-4.70) {Transfer to orthant-\\faces at some $q<p$\rmloc{\cite[Lem.~3.3]{OpenAIZ3}; Lem.~\ref{lem:transfer}}};
\node[redo]  (Ex) at (5.85,-4.70) {Exploration and\\ contour count\rmloc{\cite[\S6]{OpenAIZ3}; Prop.~\ref{prop:exploration}}};
\node[known] (Co) at (9.70,-4.70) {Boundary cycles\\ in $\Z^2$\rmloc{\cite[Lem.~3.1]{OpenAIZ3}}};
\node[redo]  (Re) at (2.00,-7.00) {Relay between\\ coarse cubes\rmloc{\cite[Lem.~5.1]{OpenAIZ3}; Lem.~\ref{lem:relay}}};
\node[redo]  (Et) at (5.85,-7.00) {Extension\\ estimate\rmloc{\cite[Lem.~4.1]{OpenAIZ3}; Lem.~\ref{lem:extension}}};
\node[known] (Fa) at (9.70,-7.00) {Failure comparison\\ (gluing inequality)\rmloc{\cite[Cor.~2.3]{OpenAIZ3}}};
\draw[use] (F) -- (F |- T1.south);
\draw[use] (C) -- (C |- T1.south);
\draw[use] (P) -- (P |- T1.south);
\draw[use] (T1) -- (T2);
\draw[use] (Tr) -- (F);
\draw[use] (Ex.north west) -- (F.south east);
\draw[use] (Co) -- (Ex);
\draw[use] (Co) -- (P);
\draw[use] (Re.north east) -- (Ex.south west);
\draw[use] (Et) -- (Re);
\draw[use] (Fa) -- (Et);
\node[tool, text width=11.0cm] (S1) at (5.85,-8.55) {Harris's inequality for finitely many independent bits (Lemma~\ref{lem:harris})};
\draw[band] (2.00,-8.55 |- S1.north) -- (2.00,-7.75);
\draw[band] (5.85,-8.55 |- S1.north) -- (5.85,-7.75);
\node[sw, thmlook]  (g1) at (0.45,-9.45) {}; \node[lg] at (g1.east) {main result};
\node[sw, ourslook, rounded corners=0.6mm] (g2) at (4.05,-9.45) {}; \node[lg] at (g2.east) {our ingredient};
\node[sw, toollook, minimum width=0.85cm] (g3) at (7.80,-9.45) {}; \node[lg] at (g3.east) {shared technique};
\node[sw, knownlook] (g4) at (0.45,-10.00) {}; \node[lg] at (g4.east) {existing result};
\node[sw, redolook]  (g5) at (4.05,-10.00) {}; \node[lg] at (g5.east) {existing result or argument, adapted here};
\draw[use]  (0.18,-10.55) -- (0.72,-10.55) node[lg] {used in proof};
\draw[band] (3.78,-10.55) -- (4.62,-10.55) node[lg] {technique used by a step in the column};
\end{tikzpicture}%
\end{NoHyper}
\caption{How Theorem~\ref{thm:main} and its corollaries are proved. A solid arrow means that its
source is used in the proof of its target; only the main dependencies are drawn, and the grey
arrows from the bottom band mark the two columns that contain a step using Harris's inequality: the
transfer (Lemma~\ref{lem:transfer}) and the extension estimate (Lemma~\ref{lem:extension}). Box styles give
provenance; grey labels give the source of each step and where it is proved here.
Section~\ref{sec:ideas} explains the scheme, and Section~\ref{sec:fsc-proof} lists the existing
results that we adapt and what changes in each.}
\label{fig:roadmap}
\end{figure}

\paragraph{Finite-size criteria.} A classical route to $\theta(p_c)=0$ is a \emph{finite-size
criterion}: an event $E$ in a finite box such that $\Pp_p(E)>1-\delta$ implies $\theta(p)>0$. Such
an $E$ would make $\{p:\theta(p)>0\}$ open and hence exclude $p_c$
(see~\cite[p.~2]{KozmaNitzan2024} and~\cite[p.~1]{DuminilCopinKozmaTassion2019}). Grimmett and
Marstrand~\cite{GrimmettMarstrand1990} proved a version with sprinkling, in which the conclusion
holds at $p+\varepsilon$ in a slab; Duminil-Copin, Kozma and Tassion~\cite{DuminilCopinKozmaTassion2019}
made it quantitative, again with a sprinkle. A sprinkle above $p$ is of no use at $p_c$.

\paragraph{The criterion hidden in the $\Z^3$ proof.} Our starting observation is that the
self-contained proof of~\cite{OpenAIZ3} is a finite-size criterion of the right kind, once one
records where the contradiction hypothesis enters. That proof assumes $\theta(p)>0$, uses the
$0$--$1$ law to find a box $\Lam_m$ that meets the infinite cluster with probability very close to
one, and deduces that $\Lam_m$ is joined, inside a larger cube, to each of the $N_d$ orthant-faces of
that cube with high probability. This is needed only at three radii $\ell\in\{2r,2r+1,10r\}$, so the
bounds persist at some $q<p$; from there on, an extension estimate, a relay between neighbouring
coarse cubes and an adaptive exploration of a planar coarse lattice build an infinite cluster at
$q$, using only explicit finite inequalities. We replace the use of $\theta(p)>0$ by the single
finite-box hypothesis
\[
\Pp_p\bigl(\Lam_m\lrin{\Lam_{10r}}\partial\Lam_{10r}\bigr)>1-(\gamma/2)^{N_d},
\]
where $\gamma$ is a small explicit error budget, and obtain Proposition~\ref{prop:fsc}: under
explicit conditions on the integers $K,R,r$ it gives $\theta(q)>0$ for some $q\in(p/2,p)$, hence
$p>p_c$. The proof is a re-derivation
of~\cite[\S\S3--6]{OpenAIZ3} in $d$ dimensions; only the transfer step
(Lemma~\ref{lem:transfer}) changes in substance.

\paragraph{The converter.} At $p=p_c$ the conclusion $p>p_c$ is false, so the hypothesis must fail:
\[
\Pp_{p_c}\bigl(\Lam_m\lrin{\Lam_{10r(m)}}\partial\Lam_{10r(m)}\bigr)\le1-c_0\qquad\text{for every }m\ge1,
\]
with $c_0=(\gamma/2)^{N_d}$. This is a crossing bound for the annulus between $\Lam_m$ and
$\partial\Lam_{10r(m)}$. A path from the origin to $\partial\Lam_N$ must cross every annulus of the
sequence $\Lam_{m_i}\subset\Lam_{10r(m_i)}$ that fits in $\Lam_N$, and these crossing events depend
on disjoint sets of bits. Independence turns the $k(N)$ crossings into the factor $(1-c_0)^{k(N)}$
(Lemma~\ref{lem:converter}). This product over annuli is the standard argument, and a crossing bound
at the critical point obtained from a finite criterion already appears on slabs
in~\cite{NewmanTassionWu2015}; what is new here is that the crossing bound at $p_c$ on $\Z^d$ comes
from the finite-size criterion (see the discussion after Lemma~\ref{lem:converter}). The scales
$K,R,r$ must be explicit at the unknown point $p_c$; they
are, because they depend on $p$ only through the elementary bounds $p_-\le p_c\le p_+$
(Lemma~\ref{lem:pc-bounds}).

\paragraph{Why $\lstar$.} The rate is governed by how fast the scales grow. In the extension
estimate a reached boundary point is made useful by a fully open \emph{seed box} of radius $m$,
which costs probability $e^{-\Theta(m^d)}$, so one needs $K\approx e^{\Theta(m^d)}$ attempts. These
attempts are found on a layer around a box, chosen by a finite-energy argument that closes up to
$L\approx K$ bits at cost $(1-p)^L$, so the number of layers is $R\approx e^{\Theta(L)}$. Hence
$r(m)=\exp(\exp(\Theta(m^d)))$, the annulus sequence $m_i$ is a tower, and $k(N)\approx\lstar N$
(Section~\ref{sec:constants} gives the exact values).
Section~\ref{sec:ceiling} shows that this is exactly the rate of the method, and that both
exponentials must be removed to reach $(\log N)^{-c}$; Section~\ref{sec:open} states the missing
estimates.

\subsection{Organization}

Section~\ref{sec:criterion} states the finite-size criterion and the converter, defines the
constants and deduces Theorem~\ref{thm:main}. Section~\ref{sec:fsc-proof} proves the criterion, with the routine
$d$-dimensional re-derivations of the extension, relay and exploration steps in
Appendix~\ref{app:steps}. Section~\ref{sec:corollaries} proves the corollaries.
Section~\ref{sec:ceiling} shows that the method gives exactly the type $\exp(-\Theta(\lstar N))$ and
explains why, and Section~\ref{sec:open} states open problems. Appendix~\ref{app:constants} checks
the constants.

\section{The finite-size criterion and the converter}\label{sec:criterion}

\subsection{Notation}\label{sec:notation}

$\Lam_b(u)=u+\Lam_b$ and $\partial\Lam_b(u)=\{x:\norm{x-u}_\infty=b\}$. A bit is \emph{internal}
to a vertex set $W$ if it is a vertex of $W$ (site) or an edge with both endpoints in $W$ (bond).
For vertex sets $A,B,W$ we write $A\lrin{W}B$ if there is an open path from $A$ to $B$ all of whose
vertices lie in $W$ (and, for bonds, all of whose edges are internal to $W$); this event depends only
on the bits internal to $W$. Paths of length zero are allowed. Since a path from $0$ to
$\partial\Lam_n$ can be stopped at its first visit to $\partial\Lam_n$,
$\pi(n)=\Pp_{p_c}(0\lrin{\Lam_n}\partial\Lam_n)$.

For $i\in\{1,\dots,d\}$, $\sigma\in\{\pm1\}$ and $\varepsilon\in\{\pm1\}^{\{1,\dots,d\}\setminus\{i\}}$,
the \emph{orthant-face}
\[
F_{i,\sigma}^{\varepsilon}(u,b)=\{u+x:\ x_i=\sigma b,\ 0\le\varepsilon_jx_j\le b\ (j\ne i)\}
\]
is a face of $\Lam_b(u)$ cut in half in every transverse coordinate. There are $N_d=d\,2^d$ of
them, and their union is $\partial\Lam_b(u)$. A \emph{rectangle} is a nonempty set
$B=\prod_{h=1}^d([a_h,b_h]\cap\Z)$, and $B^{(j)}$ is its expansion by $j$ in every coordinate
direction.

\subsection{The criterion}

\begin{proposition}[finite-size criterion]\label{prop:fsc}
Let $d\ge3$, and let $f,\delta,\eta,\tau,\gamma\in(0,1)$ satisfy
\begin{gather*}
\text{(B0)}\ \ f<\tfrac12\ \text{and}\ \sum_{n\ge1}2n\,3^n(2f)^{n/7}<1;\qquad
\text{(B1)}\ \ \delta+\frac{4(d+10)\eta}{\delta}<f;\\
\text{(B2)}\ \ \tau<\eta/4;\qquad\text{(B3)}\ \ \gamma<\delta;\qquad\text{(B4)}\ \ 2\gamma/\tau<\eta/4.
\end{gather*}
Let $p\in(0,1)$, $m\ge1$, $\rho_0=(p/2)^{M(m)+1}$, and let $K,R,r$ be positive integers such that,
with $L=K(8m+5)^d$ and $\alpha=(1-p)^L$,
\[
\text{(S1)}\ \ \frac{4}{K\rho_0}<\frac\eta4;\qquad\text{(S2)}\ \ R>m;\qquad
\text{(S3)}\ \ \frac{1}{\alpha(R-m)}<\frac\eta4;\qquad\text{(S4)}\ \ 2r>(d+10)R+1.
\]
If
\begin{equation}\label{eq:fsc-hyp}
\Pp_p\bigl(\Lam_m\lrin{\Lam_{10r}}\partial\Lam_{10r}\bigr)>1-(\gamma/2)^{N_d},
\end{equation}
then $\theta(q)>0$ for some $q\in(p/2,p)$; in particular $p>p_c$.
\end{proposition}

For $d=3$, (B0)--(B4) and (S1)--(S3) are the conditions of~\cite[Lemma~3.3]{OpenAIZ3}, (B1) reads
$\delta+52\eta/\delta<f$, and (S4) is implied by the condition $r>100(R+1)$ used there. The
proposition is proved in Section~\ref{sec:fsc-proof}.

\begin{remark}[slack]\label{rem:slack}
The proof of Proposition~\ref{prop:fsc} uses only $d\ge2$, and (S4) can be weakened to
$(d+10)R\le2r$: its uses are $dR<4r$, $(d+10)R+1\le6r$, $(d+10)R\le8r$ and $2r+(d+10)R\le4r$ in the
relay geometry of Lemma~\ref{lem:relay}, and $2r>m$ in Lemma~\ref{lem:transfer}, and all follow
from $(d+10)R\le2r$ together with (S2). We keep the statement as it is, since $d=2$ is covered by
classical results and the choice $r(m)=(d+97)(R(m)+1)+1$ of Section~\ref{sec:constants} satisfies
(S4).
\end{remark}

\subsection{The converter}

\begin{lemma}[annulus converter]\label{lem:converter}
Let $c_*\in(0,1)$, and suppose that for every $m\ge1$ an integer $r(m)>m$ is given with
\[
\Pp_{p_c}\bigl(\Lam_m\lrin{\Lam_{10r(m)}}\partial\Lam_{10r(m)}\bigr)\le1-c_* .
\]
Let $m_0=1$, $m_{i+1}=10r(m_i)$ (bond) or $10r(m_i)+1$ (site), and $k(N)=\max\{k\ge0:m_k\le N\}$.
Then $\pi(N)\le(1-c_*)^{k(N)}$ for every $N\ge1$.
\end{lemma}

\begin{proof}
Put $r_i=r(m_i)$ and $A_i=\{\Lam_{m_i}\lrin{\Lam_{10r_i}}\partial\Lam_{10r_i}\}$.

\emph{Each $A_i$ depends only on an annular set $S_i$ of bits.} Take an open path witnessing $A_i$
and its \emph{last} vertex $x_0$ in $\Lam_{m_i}$. The rest of the path, $x_0,x_1,\dots,x_k$, has
$x_1,\dots,x_k\notin\Lam_{m_i}$, $x_k\in\partial\Lam_{10r_i}$ and all $x_j\in\Lam_{10r_i}$; here
$k\ge1$, since $\partial\Lam_{10r_i}\cap\Lam_{m_i}=\varnothing$ as $r_i>m_i$. Since $x_1\notin\Lam_{m_i}$ is
adjacent to $x_0$, $\norm{x_0}_\infty=m_i$. Conversely every such path witnesses $A_i$. Hence $A_i$
is measurable with respect to
\begin{itemize}
\item (bond) $S_i=\{$edges internal to $\Lam_{10r_i}$ and not internal to $\Lam_{m_i}\}$: the edge
$\{x_0,x_1\}$ has $x_1\notin\Lam_{m_i}$, every later edge has both endpoints outside $\Lam_{m_i}$, and
every edge has both endpoints in $\Lam_{10r_i}$;
\item (site) $S_i=\{x:m_i\le\norm{x}_\infty\le10r_i\}$, which contains every vertex of the path,
$x_0$ included.
\end{itemize}

\emph{The sets $S_i$ are pairwise disjoint.} For bonds, $m_{i+1}=10r_i$, so $S_i$ consists of edges
internal to $\Lam_{m_{i+1}}$, while no edge of $S_{i+1}$ is internal to $\Lam_{m_{i+1}}$. The edges
inside the faces of $\partial\Lam_{m_{i+1}}$ are internal to $\Lam_{m_{i+1}}$ and lie only in the
range of $S_i$; the edges leaving $\partial\Lam_{m_{i+1}}$ outwards are not internal to
$\Lam_{10r_i}=\Lam_{m_{i+1}}$ and lie only in the range of $S_{i+1}$. Since the $m_j$ increase, the
same separation holds between $S_i$ and $S_j$ for $j\ge i+2$. For sites, $m_{i+1}=10r_i+1$ and the
ranges $[m_i,10r_i]$ and $[10r_i+1,10r_{i+1}]$ of the sup-norm are disjoint. (With
$m_{i+1}=10r_i$ the sites of $\partial\Lam_{10r_i}$ would be shared, which is why sites need the
extra $1$.) So $A_0,A_1,\dots$ are independent under the product measure $\Pp_{p_c}$.

\emph{Inclusion.} If $i<k(N)$ then $m_{i+1}\le N$, so $10r_i\le N$. An open path from $0\in\Lam_{m_i}$
to $\partial\Lam_N$, stopped at its first visit to $\partial\Lam_{10r_i}$ (the sup-norm changes by
at most one per step), witnesses $A_i$. Hence $\{0\lr\partial\Lam_N\}\subseteq\bigcap_{i<k(N)}A_i$
and, by independence,
\[
\pi(N)\le\prod_{i<k(N)}\Pp_{p_c}(A_i)\le(1-c_*)^{k(N)}.\qedhere
\]
\end{proof}

No ergodic theorem, $0$--$1$ law or uniqueness statement enters. The product over disjoint annuli is
the standard argument by which annulus-crossing bounds give decay of $\pi(N)$, as in the
Russo--Seymour--Welsh route to polynomial decay in two dimensions (see~\cite{Grimmett1999}). Newman,
Tassion and Wu already derive a crossing bound at the critical point from a finite criterion, and
then one-arm decay by this product, on slabs~\cite[Lemma~3.13 and \S3.8]{NewmanTassionWu2015}. What
is new here is that the crossing bound at $p_c$ on $\Z^d$ is obtained from the finite-size
criterion: the hypothesis of Lemma~\ref{lem:converter} will be supplied by
Proposition~\ref{prop:fsc} at $p=p_c$.

\subsection{Constants}\label{sec:constants}

Put $f=10^{-8}$ and $\delta=5\cdot10^{-9}$. For $d=3$ put
$\eta=4\cdot10^{-19}$, $\tau=9\cdot10^{-20}$ and $\gamma=4\cdot10^{-39}$; for $d\ge4$ put
\[
\eta=\eta_d=\frac{\delta^2}{5(d+10)},\qquad\tau=\tau_d=\frac{\eta_d}{5},\qquad
\gamma=\gamma_d=\frac{\eta_d^2}{50}.
\]
These are the error budgets of Proposition~\ref{prop:fsc}. Let
\[
c_0(d)=(\gamma/2)^{N_d},\qquad\text{so that}\quad c_0(3)=(2\cdot10^{-39})^{24}=2^{24}\cdot10^{-936}\approx1.68\cdot10^{-929}.
\]
Let $p_-=1/(2d-1)$; let $p_+=0.911$ for bond and $p_+=1-10^{-8}$ for site percolation; and let
$a=\ln(1/(1-p_+))$. For $m\ge1$ define the integers
\begin{gather*}
K(m)=\Bigl\lfloor\frac{16}{\eta}\Bigl(\frac2{p_-}\Bigr)^{M(m)+1}\Bigr\rfloor+1,\qquad L(m)=K(m)(8m+5)^d,\\
R(m)=m+\Bigl\lfloor\frac{4e^{aL(m)}}{\eta}\Bigr\rfloor+1,\qquad r(m)=(d+97)\bigl(R(m)+1\bigr)+1,
\end{gather*}
the sequence $m_0=1$, $m_{i+1}=10\,r(m_i)$ (bond) or $m_{i+1}=10\,r(m_i)+1$ (site), and, as in
Theorem~\ref{thm:main},
\[
k(N)=\max\{k\ge0:m_k\le N\}.
\]
Finally let
\[
\Phi_d=(M(1)+1)\ln(2(2d-1))+\ln(17/\eta)+d\ln13+\ln(a+1)\qquad\text{and}\qquad j_1(d)=2+\lstar\Phi_d .
\]
These are the constants of Theorem~\ref{thm:main}.

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}

Two elementary inputs make the scales explicit at the unknown point $p_c$ and count the annuli.
Their proofs are in Appendix~\ref{app:constants}.

\begin{lemma}[explicit bounds on $p_c$]\label{lem:pc-bounds}
For bond and site percolation on $\Z^d$, $d\ge2$, $p_-=1/(2d-1)\le p_c\le p_+$, with $p_+=0.911$
(bond) and $p_+=1-10^{-8}$ (site).
\end{lemma}

\begin{lemma}[counting the annuli]\label{lem:count}
With the constants of Section~\ref{sec:constants}, for every $d\ge3$ and $N\ge1$,
$k(N)\ge\lfloor(\lstar N+2-j_1(d))/3\rfloor$. Moreover $j_1(d)=5$ for $3\le d\le10$ in both models.
\end{lemma}

\begin{lemma}[the budgets]\label{lem:budgets}
For every $d\ge3$ the constants $f,\delta,\eta,\tau,\gamma$ of Section~\ref{sec:constants} satisfy
(B0)--(B4).
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $m\ge1$ and let $K=K(m)$, $R=R(m)$, $r=r(m)$. By Lemma~\ref{lem:pc-bounds},
$p_c\in[p_-,p_+]\subset(0,1)$. We check (S1)--(S4) at $p=p_c$.
\begin{itemize}
\item (S1): $\rho_0=(p_c/2)^{M+1}\ge(p_-/2)^{M+1}$ and $K>16(2/p_-)^{M+1}/\eta$, so
$4/(K\rho_0)<\eta/4$.
\item (S2): $R\ge m+1$.
\item (S3): $\alpha=(1-p_c)^L\ge(1-p_+)^L=e^{-aL}$ and $R-m>4e^{aL}/\eta\ge4/(\eta\alpha)$.
\item (S4): $2r\ge2(d+97)(R+1)>(d+10)R+1$.
\end{itemize}
By Lemma~\ref{lem:budgets}, (B0)--(B4) hold. If
$\Pp_{p_c}(\Lam_m\lrin{\Lam_{10r}}\partial\Lam_{10r})>1-c_0(d)$, with $c_0(d)=(\gamma/2)^{N_d}$,
Proposition~\ref{prop:fsc} would give $\theta(q)>0$ for some $q<p_c$, contradicting the definition
of $p_c$. Hence the hypothesis of Lemma~\ref{lem:converter} holds with $c_*=c_0(d)$ and $r(m)>m$,
and $\pi(N)\le(1-c_0(d))^{k(N)}$. Lemma~\ref{lem:count} gives the bound on $k(N)$ and the value of
$j_1$, and~\eqref{eq:main-low} follows from $1-x\le e^{-x}$.
\end{proof}

Proposition~\ref{prop:fsc} is applied at $p=p_c$, and the exact value of $p_c$ enters only through
$p_-\le p_c\le p_+$.

\section{Proof of the finite-size criterion}\label{sec:fsc-proof}

We follow the proof of $\theta(p_c)=0$ on $\Z^3$ in~\cite[\S\S3--6]{OpenAIZ3}, which builds on the
renormalization scheme of Kozma and Nitzan~\cite[\S4]{KozmaNitzan2024} and on the seed-and-exploration
method of Grimmett and Marstrand~\cite{GrimmettMarstrand1990}. The proof has two parts. The transfer
lemma (Lemma~\ref{lem:transfer}) turns the hypothesis~\eqref{eq:fsc-hyp} into connection bounds to
orthant-faces at some $q\in(p/2,p)$; it is the only step that uses~\eqref{eq:fsc-hyp}, and the
only one that differs in substance from~\cite{OpenAIZ3}. The extension estimate, the relay between
coarse cubes and the adaptive exploration (Section~\ref{sec:steps}) then build an infinite cluster at
$q$ from these bounds and the inequalities (B0)--(B4), (S1)--(S4). Their proofs are routine
$d$-dimensional versions of~\cite[\S\S4--6]{OpenAIZ3} and are given in Appendix~\ref{app:steps};
Table~\ref{tab:changes} lists what changes.

\emph{Standing assumptions for this section and Appendix~\ref{app:steps}:} $d\ge3$; $f,\delta,\eta,\tau,
\gamma$ satisfy (B0)--(B4); $p\in(0,1)$, $m\ge1$ and $K,R,r$ satisfy (S1)--(S4); and~\eqref{eq:fsc-hyp}
holds.

\subsection{Inputs}\label{sec:inputs}

\begin{lemma}[Harris's inequality~\cite{Harris1960}]\label{lem:harris}
For finitely many independent bits, any two increasing events $A,B$ satisfy
$\Pp(A\cap B)\ge\Pp(A)\Pp(B)$, and so do any two decreasing events. Consequently
$\Pp(\bigcap_iA_i)\ge\prod_i\Pp(A_i)$ for a finite family of increasing (or of decreasing) events.
\end{lemma}

The proof is by induction on the number of bits, conditioning on the last one;
see~\cite[\S3.2]{OpenAIZ3}. Our one input from the gluing inequality (Section~\ref{sec:problem}) is
the following form of it, which is proved.

\begin{theorem}[failure comparison~{\cite[Corollary~2.3]{OpenAIZ3}}]\label{thm:failure}
Consider independent bond or site percolation on a finite graph, with arbitrary individual
probabilities in $[0,1]$. Let $o$ be a vertex, $A,T$ vertex sets and $b\in[0,1]$. If
$\Pp(a\lr T)\ge1-b$ for every $a\in A$, then $\Pp(o\lr A,\ o\nlr T)\le b$. The same holds after any
deterministic set of bits has been fixed.
\end{theorem}

In~\cite{OpenAIZ3} this is derived from a joint connection comparison for hypergraphs
\cite[Proposition~2.1]{OpenAIZ3}, a hypergraph form of the gluing inequality, which covers site
percolation through the incidence hypergraph. For bond percolation it also follows from the gluing
inequality in the form $\Pp(s\lr A,\ s\lr t)\ge\Pp(s\lr A)\min_{a\in A}\Pp(a\lr t)$. This is proved
in~\cite[Theorem~1]{Gouere2026}; it also follows, with Harris's inequality,
from~\cite[Theorem~1]{BlancRenaudie2026}, and from its additive form in the
formalization~\cite[Theorem~2.2]{Leder2026}; a short derivation is in~\cite[\S2]{Pei2026LR}. These
results prove forms of Conjecture~1 of Kozma and Nitzan~\cite{KozmaNitzan2024}.
Fixing a bit means giving it probability $0$ or $1$.

\begin{lemma}[boundary cycles~{\cite[Lemma~3.1]{OpenAIZ3}}]\label{lem:contours}
There are families $\mathcal C_n$ of simple cycles of length $n$ in the dual lattice
$\Z^2+(\frac12,\frac12)$, with $|\mathcal C_n|\le2n3^n$, such that the dual edge boundary of every
finite $X\subset\Z^2$ containing $0$ contains a cycle in $\bigcup_n\mathcal C_n$. For each cycle in
$\mathcal C_n$ one can fix at least $n/7$ of its crossed primal edges with pairwise disjoint
endpoints.
\end{lemma}

A short proof is in~\cite[Lemma~3.1]{OpenAIZ3}; it is reproduced in~\cite[\S2]{Pei2026LR}.

\subsection{Transfer to orthant-faces}\label{sec:transfer}

In~\cite[proof of Lemma~3.3]{OpenAIZ3}, the assumption $\theta(p)>0$ and the $0$--$1$ law produce a
box $\Lam_m$ that meets an infinite cluster with probability close to one, hence a crossing of
$\Lam_\ell\setminus\Lam_m$ for every $\ell>m$. A square-root trick and the continuity of finite-box
probabilities then give bounds at three radii and at a smaller parameter. The symmetry and the
square-root trick go back to~\cite[\S4, Lemmas~8--9]{KozmaNitzan2024}; fixing all scales first and
then lowering the parameter by continuity of finite-box probabilities is
from~\cite[\S3.2 and proof of Lemma~3.3]{OpenAIZ3}. We feed the same two devices with the finite
hypothesis~\eqref{eq:fsc-hyp}.

\begin{lemma}[transfer]\label{lem:transfer}
There is $q\in(p/2,p)$ such that for every $\ell\in\{2r,2r+1,10r\}$, every $u\in\Z^d$ and every
orthant-face $F$ of $\Lam_\ell(u)$,
\begin{equation}\label{eq:Q}
\Pp_q\bigl(\Lam_m(u)\lrin{\Lam_\ell(u)}F\bigr)>1-\gamma. \tag{Q}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Monotonicity in $\ell$.} Let $m<\ell\le10r$. An open path from $\Lam_m$ to
$\partial\Lam_{10r}$ inside $\Lam_{10r}$ starts at sup-norm at most $m<\ell$, ends at sup-norm
$10r\ge\ell$, and changes its sup-norm by at most one per step. Stopped at its first vertex of
sup-norm $\ell$, it lies in $\Lam_\ell$, and for bonds its edges are internal to $\Lam_\ell$. Hence,
by~\eqref{eq:fsc-hyp},
\[
\Pp_p\bigl(\Lam_m\lrin{\Lam_\ell}\partial\Lam_\ell\bigr)\ge\Pp_p\bigl(\Lam_m\lrin{\Lam_{10r}}\partial\Lam_{10r}\bigr)>1-(\gamma/2)^{N_d}.
\]
The three radii exceed $m$, since $2r>(d+10)R\ge R>m$ by (S4) and (S2).

\emph{Square-root trick.} Signed permutations of the coordinates fix $\Lam_m$ and $\Lam_\ell$,
preserve $\Pp_p$, and act transitively on the $N_d$ orthant-faces of $\Lam_\ell$: they can move $i$
to any coordinate and flip $\sigma$ and each $\varepsilon_j$. So
$a_\ell(p):=\Pp_p(\text{not }\Lam_m\lrin{\Lam_\ell}F)$ does not depend on $F$. These $N_d$ events are
decreasing in the bits internal to $\Lam_\ell$, and their intersection is
$\{\text{not }\Lam_m\lrin{\Lam_\ell}\partial\Lam_\ell\}$ because the faces cover $\partial\Lam_\ell$.
By Lemma~\ref{lem:harris},
\[
a_\ell(p)^{N_d}\le\Pp_p\bigl(\text{not }\Lam_m\lrin{\Lam_\ell}\partial\Lam_\ell\bigr)<(\gamma/2)^{N_d},
\]
so $a_\ell(p)<\gamma/2$.

\emph{Continuity.} Each $a_\ell$ is a polynomial in the parameter, since it depends on finitely many
bits. As $a_\ell(p)<\gamma/2$ for the three radii, there is $q\in(p/2,p)$ with $a_\ell(q)<\gamma$ for
all three. Translation invariance gives~\eqref{eq:Q} for every $u$.
\end{proof}

The integers $K,R,r$ were fixed before $q$, and nothing below uses $q$ except through~\eqref{eq:Q}
and $p/2<q<p$.

\subsection{Extension, relay and exploration}\label{sec:steps}

Fix $q$ as in Lemma~\ref{lem:transfer}. The first step extends a connection: if a vertex $o$ reaches
a box $B$, then it reaches, with almost the same probability, any target $T$ that every point near
$B$ hits through an orthant-face.

\begin{lemma}[extension estimate]\label{lem:extension}
Let $G$ be a finite subgraph of $\Z^d$ that contains a rectangle $D$ and every edge internal to $D$.
The bits of $G$ are independent, with parameter $q$ on every bit internal to $D$ and arbitrary
parameters in $[0,1]$ elsewhere. Let $o$ be a vertex of $G$, $T$ a set of vertices of $G$, and $B$
a rectangle with $B^{(R)}\subseteq D$ and $o\notin B^{(R)}$, such that for every $u\in B^{(R)}$
there is $\ell\in\{2r,2r+1,10r\}$ with $\Lam_\ell(u)\subseteq D$ and an orthant-face of
$\Lam_\ell(u)$ contained in $T$. Then, for connections in $G$,
\[
\Pp(o\lr B,\ o\nlr T)<\eta .
\]
\end{lemma}

This is~\cite[Lemma~4.1]{OpenAIZ3} in $d$ dimensions, itself an adaptation
of~\cite[Lemma~10]{KozmaNitzan2024}. The proof (Appendix~\ref{app:extension}) bounds the error by
\[
\frac{1}{\alpha(R-m)}+\frac{4}{K\rho_0}+\frac{2\gamma}{\tau}+\tau,
\]
each term below $\eta/4$ by (S3), (S1), (B4) and (B2). The first term comes from choosing a layer
around $B$ through which the cluster of $o$ enters at many points, by the disjoint closure events
of Grimmett and Marstrand~\cite{GrimmettMarstrand1990}. The second comes from a Chebyshev bound on
the number of fully open seed boxes at well-separated entrance points, the third from Harris's
inequality and~\eqref{eq:Q}, which make a seed's centre a good relay to $T$, and the last from
Theorem~\ref{thm:failure}, which glues the cluster of $o$ to the relays.

The coarse geometry is as in~\cite[\S5]{OpenAIZ3}. For $v\in\Z^2$ let
$c_v=(20r+1)(v_1,v_2,0,\dots,0)\in\Z^d$, $Q_v=\Lam_{10r}(c_v)$ and $B_v=\Lam_{4r}(c_v)$. The cubes
$Q_v$ are disjoint. If $v,x$ are neighbours in $\Z^2$, then $D=Q_v\cup Q_x$ is a rectangle, and the
edges internal to $D$ are those internal to $Q_v$ or to $Q_x$ together with the \emph{interface}
$I_{vx}$ of edges between $Q_v$ and $Q_x$.

\begin{lemma}[relay between neighbouring cubes]\label{lem:relay}
Let $v,x$ be neighbours in $\Z^2$ and $D=Q_v\cup Q_x$. Let $G$ be a finite subgraph of $\Z^d$
containing $D$ and every edge internal to $D$, with independent bits, parameter $q$ on the bits
internal to $D$ and arbitrary parameters elsewhere, and let $o$ be a vertex of $G$ outside $D$.
Then, for connections in $G$, $\Pp(o\lr B_v,\ o\nlr B_x)\le(d+10)\eta$.
\end{lemma}

This is~\cite[Lemma~5.1]{OpenAIZ3}, where the bound is $13\eta$ for $d=3$; the method goes back
to~\cite[Lemmas~11--12]{KozmaNitzan2024}. The proof (Appendix~\ref{app:relay}) applies
Lemma~\ref{lem:extension} along $d+10$ rectangles from $B_v$ to $B_x$: $d$ contractions, one per
coordinate, followed by ten translations.

\begin{proposition}[exploration]\label{prop:exploration}
$\theta(q)>0$.
\end{proposition}

This is~\cite[\S6, Lemmas~6.1--6.3]{OpenAIZ3}, which implements the dynamic renormalization of
Grimmett and Marstrand~\cite{GrimmettMarstrand1990} as in~\cite[(30)--(32)]{KozmaNitzan2024}. The
proof (Appendix~\ref{app:exploration}) explores the coarse cubes $Q_v$, $v\in\Z^2$, one at a time,
keeping for each pending cube a conditional probability above $1-\delta$ that the origin is joined to
its centre box. Lemma~\ref{lem:relay} bounds the conditional probability that a cube is bad by
$\delta+4(d+10)\eta/\delta<f$, and Lemma~\ref{lem:contours} with (B0) shows that the set of good
cubes is infinite with positive probability.

\begin{proof}[Proof of Proposition~\ref{prop:fsc}]
Lemma~\ref{lem:transfer} gives $q\in(p/2,p)$ with~\eqref{eq:Q}, and
Proposition~\ref{prop:exploration} gives $\theta(q)>0$. Hence $p_c\le q<p$.
\end{proof}

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
Item & \cite{OpenAIZ3} ($d=3$) & here ($\Z^d$) & where\\
\midrule
hypothesis & $\theta(p)>0$, $0$--$1$ law & finite-box bound~\eqref{eq:fsc-hyp} & Lem.~\ref{lem:transfer}\\
faces & $24$ & $N_d=d\,2^d$; margin $(\gamma/2)^{N_d}$ & Lem.~\ref{lem:transfer}\\
greedy exclusion & $(8m+5)^3$, $L=K(8m+5)^3$ & $(8m+5)^d$, $L=K(8m+5)^d$ & Lem.~\ref{lem:extension}\\
seed bits & bits internal to $\Lam_m$ & $M(m)$ & Lem.~\ref{lem:extension}\\
contraction steps & $3$ & $d$ & Lem.~\ref{lem:relay}\\
translation steps & $10$ & $10$ & Lem.~\ref{lem:relay}\\
relay bound & $13\eta$ & $(d+10)\eta$ & Lem.~\ref{lem:relay}\\
bad-vertex bound & $\delta+52\eta/\delta$ & $\delta+4(d+10)\eta/\delta$ & Prop.~\ref{prop:exploration}\\
separation & $r>100(R+1)$ & $2r>(d+10)R+1$ & Lems.~\ref{lem:transfer}, \ref{lem:relay}\\
coarse lattice & $(v_1,v_2,0)$ & $(v_1,v_2,0,\dots,0)$ & Lem.~\ref{lem:relay}, Prop.~\ref{prop:exploration}\\
range of $p$ & $(0,1)$, from $p_c<1$ & hypothesis $p\in(0,1)$ & Prop.~\ref{prop:fsc}\\
\bottomrule
\end{tabular}
\caption{What changes in passing from~\cite[\S\S3--6]{OpenAIZ3} to Proposition~\ref{prop:fsc}. The
planar contour count, freshness of the exploration and the bad-set bound are unchanged. For
$d\le190$, $r>100(R+1)$ implies $2r>(d+10)R+1$.}
\label{tab:changes}
\end{table}

\paragraph{Where the hypothesis enters.} In~\cite{OpenAIZ3} the assumption $\theta(p)>0$ is used
only in~\cite[\S3.2 and the proof of Lemma~3.3]{OpenAIZ3}, through the $0$--$1$ law and the choice
of $m$, to obtain the face bounds at radii $\ell>m$; the inclusion $p\in(0,1)$ comes from $p_c<1$.
After that step the infinite cluster at $p$ does not appear again, and $p_c$ appears only in the
final contradiction. The remaining argument uses only~\eqref{eq:Q}, $p/2<q<p$ and the finite
inequalities (B0)--(B4), (S1)--(S4). The proof has two non-explicit choices: $q$ in
Lemma~\ref{lem:transfer}, by continuity, and a layer in the extension estimate, by the pigeonhole
principle. Neither enters $K$, $R$, $r$ or the margin $(\gamma/2)^{N_d}$. The scales depend on $p$
only through $\rho_0=(p/2)^{M(m)+1}$ and $\alpha=(1-p)^L$, which is why they can be made explicit at
$p_c$ from the bounds of Lemma~\ref{lem:pc-bounds}.

\section{Proofs of the corollaries}\label{sec:corollaries}

\begin{proof}[Proof of Corollary~\ref{cor:modulus}]
Let $E_n=\{0\lrin{\Lam_n}\partial\Lam_n\}$, an increasing event depending on the $M(n)$ bits internal
to $\Lam_n$; then $\theta(p)\le\Pp_p(E_n)$. Couple all parameters through independent uniform
variables $U_b$, declaring bit $b$ open at parameter $p$ if $U_b\le p$. If $E_n$ holds at $p$ but
not at $p_c$, some bit internal to $\Lam_n$ has $U_b\in(p_c,p]$. Hence
$\Pp_p(E_n)\le\pi(n)+M(n)(p-p_c)$, and Theorem~\ref{thm:main} gives the first claim.

Now let $\varepsilon=p-p_c\in(0,e^{-16d^2}]$ and $n=\lfloor\varepsilon^{-1/(2d)}\rfloor\ge1$. Then
$M(n)\le d(2n+1)^d\le d(3n)^d\le d\,3^d\varepsilon^{-1/2}$, so the second term is at most
$d\,3^d\sqrt\varepsilon$. For the first term put $x=1/\varepsilon$ and $t=\ln x\ge16d^2$. Since
$n\ge x^{1/(2d)}/2$, we have $\ln n\ge t/(2d)-\ln2\ge\ln t$; indeed
$2d\ln t+2d\ln2\le2d(\sqrt t+1)\le t$ when $\sqrt t\ge4d$, using $\ln t\le\sqrt t$ for $t\ge144$. Hence
$\lstar n=1+\lstar(\ln n)\ge1+\lstar(\ln\ln x)=\lstar x-1$, and by Theorem~\ref{thm:main}
$k(n)\ge\lfloor(\lstar n+2-j_1)/3\rfloor\ge\lfloor(\lstar(1/\varepsilon)+1-j_1)/3\rfloor$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tail}]
Let $n\ge3^d$ and $j=\lfloor(n^{1/d}-1)/2\rfloor\ge1$. If $0\nlr\partial\Lam_j$, then $C_0$ has no
vertex of sup-norm at least $j$, since a path from $0$ to such a vertex visits $\partial\Lam_j$. So
$|C_0|\le(2j-1)^d\le(n^{1/d}-2)^d<n$. Hence $\Pp_{p_c}(|C_0|\ge n)\le\pi(j)$, and
Theorem~\ref{thm:main} gives the second inequality.
\end{proof}

\section{The limits of the method}\label{sec:ceiling}

This section explains why Theorem~\ref{thm:main} has the type $\exp(-\Theta(\lstar N))$, what kind of
finite-size criterion can feed the converter at all, and where the cost sits.

\subsection{The rate of the method}

\begin{proposition}\label{prop:ceiling}
With the scales of Theorem~\ref{thm:main}, $m_{i+1}\ge\exp(\exp(m_i))$ for every $i\ge0$. Hence
\[
\Bigl\lfloor\frac{\lstar N+2-j_1(d)}{3}\Bigr\rfloor\le k(N)\le\frac{\lstar N}{2}\qquad(N\ge1).
\]
\end{proposition}

\begin{proof}
The lower bound is Lemma~\ref{lem:count}. Since $2/p_-=2(2d-1)\ge10$ and
$M(m)+1\ge(2m+1)^d$ (for bonds because $2dm\ge2m+1$),
$K(m)\ge(2/p_-)^{M(m)+1}\ge10^{(2m+1)^d}\ge e^m$. As $a\ge\ln(1/0.089)>1$ and $L(m)\ge K(m)$, we
get $R(m)>4e^{aL(m)}/\eta\ge e^{K(m)}\ge\exp(e^m)$, and $m_{i+1}\ge10r(m_i)>R(m_i)$. For
$x\ge1$, $\lstar\exp(\exp(x))=2+\lstar x$, and $\lstar$ is nondecreasing, so
$\lstar m_{i+1}\ge\lstar m_i+2$ and $\lstar m_k\ge2k$. If $m_k\le N$ then $2k\le\lstar N$.
\end{proof}

So the method gives exactly $\exp(-\Theta(\lstar N))$. Proposition~\ref{prop:ceiling} is proved for
the scales of Theorem~\ref{thm:main}, but better constants $c_0$ or another choice of $K,R,r$ cannot
change the type: (S1) forces $K=e^{\Omega(m^d)}$ and (S3) forces $R=e^{\Omega(L)}$
(Section~\ref{sec:bottleneck}). The type is set by the growth of the scale ratio, as the following
form of the converter makes explicit.

\begin{lemma}[converter with a general ratio]\label{lem:converter-general}
Let $c_*\in(0,1)$, $m_0\ge1$, and let $\varrho:\N\to\N$ satisfy $\varrho(m)>m$. Suppose that
$\Pp_{p_c}(\Lam_m\lrin{\Lam_{\varrho(m)}}\partial\Lam_{\varrho(m)})\le1-c_*$ for every $m\ge m_0$. Let
$m_{i+1}=\varrho(m_i)$ (bond) or $\varrho(m_i)+1$ (site) and $k_\varrho(N)=\max\{k\ge0:m_k\le N\}$.
Then $\pi(N)\le(1-c_*)^{k_\varrho(N)}$ for every $N\ge m_0$.
\end{lemma}

The proof is that of Lemma~\ref{lem:converter}, with $\varrho(m_i)$ in place of $10r_i$. The number
$k_\varrho(N)$ of annuli below $N$ is of the order of $\log N$ when $\varrho(m)=\lceil Cm\rceil$
($C>1$), of $\log\log N$ when $\varrho(m)=\lceil m^C\rceil$ ($C>1$, $m_0\ge2$), and of $\lstar N$
when $\varrho(m)=\lceil\exp(m^C)\rceil$ or $\varrho(m)=\lceil\exp(\exp(Cm^d))\rceil$, the growth of
$10r(m)$ in Theorem~\ref{thm:main}. Here ``of the order of'' means bounded above and below by constant multiples
for large $N$. The corresponding rates are $N^{-c}$, $(\log N)^{-c}$ and $\exp(-c\lstar N)$.
Removing one of the two exponentials in $r(m)$ therefore changes only $c$; reaching
$(\log N)^{-c}$ requires a criterion with a polynomial ratio.

\subsection{Which criteria feed the converter}\label{sec:sprinkle}

Proposition~\ref{prop:fsc} concludes at a parameter below $p$. This is more than the converter needs,
but a criterion that concludes only above $p$ must allow the excess to tend to zero.

\begin{proposition}\label{prop:sprinkle}
Let $c_*\in(0,1)$, $m_0\ge1$ and $\varrho:\N\to\N$ with $\varrho(m)>m$, and let
$E_m=\{\Lam_m\lrin{\Lam_{\varrho(m)}}\partial\Lam_{\varrho(m)}\}$. Suppose that for every $m\ge m_0$ and
every $p\in[p_-/2,p_+]$, if $\Pp_p(E_m)>1-c_*$ then $\theta(p')>0$ for every $p'>p$. Then
$\Pp_{p_c}(E_m)\le1-c_*$ for every $m\ge m_0$, and therefore $\pi(N)\le(1-c_*)^{k_\varrho(N)}$ for
every $N\ge m_0$. The same holds if the conclusion is $\theta(p)>0$.
\end{proposition}

\begin{proof}
Suppose $\Pp_{p_c}(E_m)>1-c_*$. Since $E_m$ depends on finitely many bits, $p\mapsto\Pp_p(E_m)$ is a
polynomial; as $p_c\ge p_->p_-/2$ (Lemma~\ref{lem:pc-bounds}), there is $p\in[p_-/2,p_c)$ with
$\Pp_p(E_m)>1-c_*$. Then $\theta(p')>0$ for every $p'\in(p,p_c)$ (or $\theta(p)>0$), contradicting
the definition of $p_c$. Lemma~\ref{lem:converter-general} gives the bound on $\pi$.
\end{proof}

The point is that the scales and the margin $c_*$ must not depend on the sprinkle $p'-p$, which can
then be taken to zero. This is the finite-event continuity of Lemma~\ref{lem:transfer}. The
quantitative criterion of Duminil-Copin, Kozma and
Tassion~\cite[Theorem~7]{DuminilCopinKozmaTassion2019} does not have this form. It assumes, at a
single $p$ and for scales $k\le K\le n\le N$ with $K\le\varepsilon^2n$, that
$\Pp_p(0\lr\partial\Lam_N)\ge\varepsilon$, that $\Pp_p(\Lam_k\lr\partial\Lam_N)\ge1-e^{-1/\varepsilon}$,
and that two two-arm probabilities are at most $e^{-1/\varepsilon}$, and concludes that the origin
percolates in a slab at $p+C\varepsilon$. The sprinkle $C\varepsilon$ is tied to the margins
$e^{-1/\varepsilon}$ and to the one-arm lower bound $\varepsilon$, so it cannot be taken to zero with
the margins fixed, and a conclusion at $p_c+C\varepsilon$ contradicts nothing. Duminil-Copin, Kozma
and Tassion also explain that their rate is limited by the use of the
Kahn--Kalai--Linial inequality, and that a first version of their argument, with Grimmett--Marstrand
seeds, gave $p_c(\mathrm{Slab}_n)<p_c+C/\log\log\log\log n$~\cite[p.~5]{DuminilCopinKozmaTassion2019}.

\subsection{Where the two exponentials come from}\label{sec:bottleneck}

The relay and the exploration need only $r\asymp(d+10)R$, and the transfer lemma needs nothing more.
Both exponentials in $r(m)=\exp(\exp(\Theta(m^d)))$ come from the extension estimate,
Lemma~\ref{lem:extension}.
\begin{enumerate}
\item \emph{Seed cost.} A reached entrance point is made useful by demanding that the box
$\Lam_m(v_y)$ around a nearby centre $v_y$ be fully open, which has probability at least
$\rho_0=(p/2)^{M(m)+1}=e^{-\Theta(m^d)}$. The seed is what lets Harris's inequality
turn~\eqref{eq:Q}, a statement about the box $\Lam_m(v_y)$, into a statement about the single
vertex $v_y$ that $o$ actually reaches. A Chebyshev bound over $K$ disjoint seed boxes requires
$K\rho_0\gg1/\eta$, which is (S1): $K=e^{\Theta(m^d)}$.
\item \emph{Finite-energy layer choice.} The $K$ seed boxes must sit at distinct, well-separated
entrance points of one layer, so the layer must carry at least $L=K(8m+5)^d$ entrances. Layers with
fewer entrances are paid for by closing them, at cost $\alpha=(1-p)^L$, and a pigeonhole over $R-m$
layers requires $R-m>4/(\eta\alpha)$, which is (S3): $R=\exp(\Theta(L))=\exp(\exp(\Theta(m^d)))$.
\end{enumerate}
The two-arm bounds of Cerf~\cite{Cerf2015}, and their bond version uniform in $p$
\cite[Proposition~1]{DuminilCopinKozmaTassion2019}, do not touch either step. In the argument of
Kozma and Nitzan they serve a uniqueness step~\cite[Lemma~7]{KozmaNitzan2024}; the route
of~\cite{OpenAIZ3} has no uniqueness step, since the quality of a relay is a conditional probability
and Theorem~\ref{thm:failure} does the gluing.

\begin{remark}[a heuristic ceiling in high dimension]\label{rem:highd}
The following is a heuristic, not a result. In dimensions where $\pi(n)\asymp n^{-2}$ and the
critical two-point function is of order $|x|^{2-d}$, a second-moment count of the points of $\Lam_m$
joined to $\partial\Lam_{Cm}$ suggests that $\Pp_{p_c}(\Lam_m\lr\partial\Lam_{Cm})\to1$ as
$m\to\infty$ for fixed $C$. Aizenman's theorem that spanning clusters proliferate in a large critical
cube when $d>6$, under a hypothesis on the two-point function~\cite{Aizenman1997}, points the same
way. If so, no finite-size criterion with a linear ratio and a fixed margin holds in those
dimensions, and a proof of polynomial decay through the converter must use that the dimension is
small. We have not worked out the dimension range of the second-moment count.
\end{remark}

\begin{remark}[where independence and nearest-neighbour structure are used]\label{rem:countermodels}
Two models with an infinite cluster at criticality show which hypotheses the argument needs. In
one-dimensional long-range percolation with $J(x)\asymp|x|^{-2}$, $\theta(p_c)>0$
\cite{AizenmanNewman1986}. There the layer choice of the extension estimate fails, because a
path can enter $B^{(j)}$ through a long edge from far away and no bounded set of closures blocks
it; the exploration needs a planar coarse lattice; and the inclusion step of the converter fails,
because a path can jump over $\partial\Lam_{10r_i}$. For the random-cluster model on the square
lattice with cluster weight larger than $4$ the wired measure is ordered at
criticality~\cite{DuminilCopinEtAl2017}. There the argument uses independence in lowering the
parameter in Lemma~\ref{lem:transfer}, in the fact that the bits inside a box have law $\Pp_q$
whatever lies outside (extension estimate and exploration), in the freshness of unrevealed bits
during the exploration, in Theorem~\ref{thm:failure}, and in the product over annuli in the
converter; the clearest breaks are the lowering of the parameter and the law of the bits inside a
box.
\end{remark}

\section{Open problems}\label{sec:open}

Theorem~\ref{thm:main} is very far from the expected polynomial decay. By
Lemma~\ref{lem:converter-general}, the rate is set by the ratio of a finite-size criterion that holds
with a fixed margin, and by Section~\ref{sec:bottleneck} the ratio of Proposition~\ref{prop:fsc} is set
by the extension estimate alone. We state the estimates that would improve it, in the setting of
Lemma~\ref{lem:extension}: a parameter $q$ at which~\eqref{eq:Q} holds at scale $m$ with a small
$\gamma$, and $G,D,o,T,B$ as there.

\paragraph{Polynomial decay.} Cerf identified the missing ingredient of a renormalization proof
of $\theta(p_c)=0$ as ``a suitable construction helping to define a good block'', and noted that an
estimate in a box of side length proportional to $n$ would suffice~\cite[p.~5]{Cerf2015}. In the
present architecture this becomes a linear-scale extension estimate.

\begin{question}[linear-scale extension]\label{q:linear}
Let $d=3$. For every $\eta_0>0$, are there $C<\infty$ and $\gamma_0>0$ such that the following holds
for every $m\ge1$? Let $R=\lceil Cm\rceil$ and $r=\lceil((d+10)R+1)/2\rceil+1$. Whenever~\eqref{eq:Q} holds at
scale $m$ with $\gamma\le\gamma_0$ at the radii $2r,2r+1,10r$, and $G,D,o,T,B$ are as in
Lemma~\ref{lem:extension} with this $R$, we have $\Pp(o\lr B,\ o\nlr T)<\eta_0$.
\end{question}

An affirmative answer, with $\eta_0$ small enough for (B1), would give a criterion of ratio
$10r=O(m)$: the relay and the exploration use Lemma~\ref{lem:extension} only through its
conclusion and the separation (S4). By Lemma~\ref{lem:converter-general} it would give
$\pi(N)\le N^{-c}$ (we have checked this against the structure of the proof, but not written it
out). If the heuristic of Remark~\ref{rem:highd} is correct, a positive answer must use
that $d$ is small, which is why we state the question for $d=3$. On the slabs
$\Z^2\times\{0,\dots,k\}$, Newman, Tassion and Wu proved a finite criterion of exactly this
kind---linear ratio, uniform in $p$, no sprinkle~\cite[Lemma~3.11]{NewmanTassionWu2015}---and, with
it, the box-crossing property and polynomial decay at the critical point of the
slab~\cite[Theorem~3.1, Corollary~3.2]{NewmanTassionWu2015}; their proof uses quasi-planar gluing,
and its constants deteriorate as $k$ grows. Duminil-Copin notes that one cannot at present show that
crossing the box $[0,2n]\times[0,n]^{d-1}$ with probability close to one implies
$\theta(p)>0$~\cite[p.~11]{DuminilCopin2018}. Finally, a bound
$\sup_n\Pp_{p_c}(\Lam_n\lr\partial\Lam_{2n})<1$ in $d=3$ would give polynomial decay directly, by
the classical product over annuli (Lemma~\ref{lem:converter-general} with $\varrho(m)=2m$).

\paragraph{The rate $(\log N)^{-c}$.} A polynomial ratio needs both exponentials of
Section~\ref{sec:bottleneck} to go. For $m\le j<R$ let $Y_j$ be the set of vertices outside $B^{(j)}$,
adjacent to $B^{(j)}$, that $o$ reaches by an open path in the subgraph of $G$ induced outside
$B^{(j)}$.

\begin{question}[polynomial layer choice]\label{q:M1}
Are there $\kappa_1<\infty$ and $a_1,\gamma_0>0$, depending only on $d$ and $\eta$, such that for all
$m,L\ge1$, every $q$ at which~\eqref{eq:Q} holds at scale $m$ with $\gamma\le\gamma_0$, every
$G,D,o,B$ as in Lemma~\ref{lem:extension} and every integer $R>m$,
\[
\Pp_q\bigl(o\lr B,\ |Y_j|<L\text{ for every }j\in[m,R)\bigr)\le L^{\kappa_1}(R-m)^{-a_1}\ ?
\]
\end{question}

For the second question, given $A<\infty$ let $s=\lceil m^A\rceil$, let $C=B^{(j)}$ with $j\ge s$,
let $y$ be a vertex outside $C$ adjacent to $C$ and $z_y$ its neighbour in $C$, let $v_y$ be $z_y$
with each coordinate clamped to the corresponding interval of $C$ shrunk by $s$ at both ends, and let
$S_y=\{z_y\lrin{\Lam_s(v_y)}\Lam_m(v_y)\}$. Depending on the position of $z_y$, it lies inside a face,
on an edge or at a corner of $\Lam_s(v_y)$.

\begin{question}[seedless relays at polynomial cost]\label{q:M2}
Are there $A,\kappa_2<\infty$ and, for every $\gamma_1>0$, a $\gamma_0>0$ such that, with $s$ and
$S_y$ defined from this $A$ as above, the following holds whenever~\eqref{eq:Q} holds at scale $m$
with $\gamma\le\gamma_0$ and $r\ge s$, and $\Lam_\ell(v_y)\subseteq D$ has an orthant-face contained
in $T$ for some $\ell\in\{2r,2r+1,10r\}$?
\[
\text{(a)}\ \ \Pp_q(S_y)\ge s^{-\kappa_2};\qquad
\text{(b)}\ \ \Pp_q(S_y\cap\{z_y\nlr T\})\le\gamma_1\Pp_q(S_y).
\]
\end{question}

Affirmative answers to both would replace the seed boxes by the events $S_y$, and the finite-energy
layer choice by a polynomial one, making $K$, $L$ and $R$ polynomial in $m$; by
Lemma~\ref{lem:converter-general} this would give $\pi(N)\le(\log N)^{-c}$. The deduction needs two
changes that we have not written out: for Question~\ref{q:M1}, replacing the deterministic layer of
the extension estimate by the last layer $J=\max\{j:|Y_j|\ge L\}$, which is determined by the bits
outside $B^{(J)}$; and for Question~\ref{q:M2}, rewriting Steps~E3--E5 of its proof
(Appendix~\ref{app:extension}) with the events $S_y$ in place of the seed boxes, with (S1) and (B4)
adjusted. Either answer alone does not change the type: with Question~\ref{q:M2} alone, $L$ is
polynomial but the layer choice still costs $R\approx(1-p)^{-L}=\exp(m^{O(1)})$; with
Question~\ref{q:M1} alone, $R$ is polynomial in $L$ but $L\ge K\approx1/\rho_0=\exp(\Theta(m^d))$.

Part~(b) of Question~\ref{q:M2} asks that, given a boundary arm from $z_y$, a second disjoint
crossing of the annulus $\Lam_s(v_y)\setminus\Lam_m(v_y)$ be rare. The two-arm bounds
of~\cite{Cerf2015} and~\cite[Proposition~1]{DuminilCopinKozmaTassion2019} are unconditional. For
part~(a), the point-to-point lower bound at $p_c$ of van den Berg and Don~\cite{vandenBergDon2019},
proved for site percolation, needs room around both points and does not apply at the boundary of
$\Lam_s(v_y)$. A seedless relay of this kind, with full-space arms at a single parameter, is the core
of~\cite[Lemma~8]{DuminilCopinKozmaTassion2019}; the sprinkle enters only later, in their Lemma~10.

\appendix

\section{The constants}\label{app:constants}

\subsection{Proof of Lemma~\ref{lem:pc-bounds}}

\emph{Lower bound.} There are at most $2d(2d-1)^{n-1}$ self-avoiding paths of length $n$ from $0$,
and $0\lr\partial\Lam_n$ requires one of them to be open. So
$\Pp_p(0\lr\partial\Lam_n)\le2d(2d-1)^{n-1}p^n$ for bonds (with $p^{n+1}$ for sites), which tends
to $0$ when $p<1/(2d-1)$. Hence $\theta(p)=0$ for $p<1/(2d-1)$ and $p_c\ge p_-$.

\emph{Upper bound, bond.} We use the coordinate plane $\Z^2\times\{0\}^{d-2}$ and
Lemma~\ref{lem:contours}, with explicit numbers in the argument of~\cite[Lemma~3.2]{OpenAIZ3}.
Let $X$ be the open cluster of $0$ in the plane. If $X$ is finite, every primal edge crossed by its
dual boundary is closed, and that boundary contains a cycle of some $\mathcal C_n$, which crosses
$n$ distinct primal edges. By a union bound, with $y=3(1-p)$,
\[
\Pp_p(X\text{ finite})\le\sum_{n\ge1}2n3^n(1-p)^n=\frac{2y}{(1-y)^2}.
\]
For $1-p=0.089$, $y=0.267$ and $2y/(1-y)^2=0.534/0.537289<0.9939<1$. So $\theta(0.911)>0$ and
$p_c\le0.911$.

\emph{Upper bound, site.} If $0$ is open and its planar open cluster $X$ is finite, then every
crossed primal edge of the boundary has its endpoint outside $X$ closed, since that endpoint is
adjacent to an open vertex of $X$. Selecting $k\ge n/7$ crossed edges with pairwise disjoint
endpoints (Lemma~\ref{lem:contours}) and taking a union over the $2^k$ choices of one endpoint per
edge gives probability at most $[2(1-p)]^k\le[2(1-p)]^{n/7}$ per cycle. Hence
\[
\Pp_p(0\text{ is not in an infinite planar open cluster})\le(1-p)+\sum_{n\ge1}2n3^n[2(1-p)]^{n/7}.
\]
For $1-p=10^{-8}$ we have $(2\cdot10^{-8})^{1/7}\le0.0795$ (as $0.0795^7\ge2\cdot10^{-8}$), so with
$y=3\cdot0.0795=0.2385$ the sum is at most $2y/(1-y)^2<0.8226$, and the total is below $1$. So
$p_c\le1-10^{-8}$. \qed

\subsection{Proof of Lemma~\ref{lem:budgets}}

(B0) holds for $f=10^{-8}$ by the computation just made: $(2f)^{1/7}\le0.0795$ and
$\sum_n2n3^n(2f)^{n/7}\le2y/(1-y)^2<0.8226$ with $y=0.2385$. For $d=3$:
$\delta+52\eta/\delta=5\cdot10^{-9}+4.16\cdot10^{-9}<10^{-8}$; $\tau=9\cdot10^{-20}<10^{-19}=\eta/4$;
$\gamma<\delta$; and $2\gamma/\tau=8\cdot10^{-39}/(9\cdot10^{-20})<10^{-19}=\eta/4$. For $d\ge4$:
$4(d+10)\eta_d/\delta=4\delta/5$, so $\delta+4(d+10)\eta_d/\delta=9\delta/5=9\cdot10^{-9}<f$;
$\tau_d=\eta_d/5<\eta_d/4$; $\gamma_d<\delta$; and $2\gamma_d/\tau_d=\eta_d/5<\eta_d/4$. \qed

We checked these inequalities, and those in the proof of Lemma~\ref{lem:pc-bounds}, in exact rational
arithmetic.

\subsection{Proof of Lemma~\ref{lem:count}}

Write $m'$ for the successor of $m$ (that is, $10r(m)$ or $10r(m)+1$) and let
\[
\Phi_d(m)=(M(m)+1)\ln(2(2d-1))+\ln(17/\eta)+d\ln(8m+5)+\ln(a+1),
\]
so that $\Phi_d=\Phi_d(1)$.

\emph{Step 1: $\ln\ln m'\le\Phi_d(m)$ for every $m\ge1$.} We have $m'\le10(d+97)(R+1)+11\le10(d+98)(R+1)$.
With $X=4e^{aL}/\eta\ge1$, $R+1\le m+2+X\le(m+3)X$. Hence
\[
\ln m'\le aL+\ln\bigl(40(d+98)/\eta\bigr)+\ln(m+3)\le(a+1)L,
\]
because $\ln(m+3)\le(8m+5)^d\le L/2$ and $\ln(40(d+98)/\eta)\le40(d+98)+1/\eta\le8\cdot13^d/\eta\le L/2$,
using $L=K(8m+5)^d$ with $K\ge16/\eta\ge2$. Since $K\le17(2/p_-)^{M+1}/\eta$, taking logarithms gives
$\ln\ln m'\le\ln(a+1)+\ln K+d\ln(8m+5)\le\Phi_d(m)$.

\emph{Step 2: $m'\le\exp^{(3)}(m)$ for every $m\ge m_1$.} As $M+1\le d(2m+1)^d$ and
$\ln(8m+5)\le\ln13\cdot(2m+1)^d$, we have $\Phi_d(m)\le P_d(2m+1)^d$ with
\[
P_d=d\ln(2(2d-1))+\ln(17/\eta)+d\ln13+\ln(a+1).
\]
The function $x\mapsto x-\ln P_d-d\ln(2x+1)$ is increasing for $x\ge d$, and $m_1\ge d$ (by Step~3,
$m_1>e^{L(1)}>d$), so it suffices to check that it is nonnegative at $x=m_1$. Each of the four terms of $P_d$ is at most $d\ln(17/\eta)$ (note
$4d\le17/\eta$ and $a\le19$), so $\ln P_d\le\ln(68d/\eta)\le68d/\eta$. By Step~3 below,
$u:=\ln m_1\ge L(1)\ge16\cdot13^d/\eta$, so
$\ln P_d+d\ln(2m_1+1)\le68d/\eta+d(u+2)\le2du\le e^u=m_1$. Hence $P_d(2m+1)^d\le e^m$ for all
$m\ge m_1$, and then $\ln\ln m'\le\Phi_d(m)\le e^m$, that is, $m'\le\exp(\exp(e^m))$.

\emph{Step 3: the first step.} By Step~1 with $m=m_0=1$, $\ln\ln m_1\le\Phi_d$, so
$\lstar m_1\le2+\lstar\Phi_d=j_1(d)$, that is, $m_1\le\exp^{(j_1)}(1)$. Also
$m_1>R(1)>e^{aL(1)}\ge e^{L(1)}$, as $a>1$.

\emph{Step 4: counting.} By Steps~2 and~3 and induction, $m_k\le\exp^{(3(k-1))}(m_1)\le
\exp^{(3k-3+j_1)}(1)$ for $k\ge1$. If $\lstar N\ge3k-2+j_1$, then $\ln^{(3k-3+j_1)}N>1$, that is,
$N>\exp^{(3k-3+j_1)}(1)\ge m_k$, so $k(N)\ge k$. Taking $k=\lfloor(\lstar N+2-j_1)/3\rfloor$ gives the
claim (it is trivial when this is not positive).

\emph{Values.} For $d=3$, $\Phi_3\le180.8$ (bond) and $\Phi_3\le120.4$ (site). As
$\ln180.8<5.2$, $\ln5.2<1.65$ and $\ln1.65<1$, $\lstar\Phi_3=3$ and $j_1(3)=5$ in both models. The
same computation, carried out with interval arithmetic, gives $j_1(d)=5$ for $3\le d\le10$ in both
models (the smallest margin is bond percolation in $d=10$, where $\ln^{(3)}\Phi_{10}\approx0.975$),
and $j_1(20)=j_1(50)=6$. For $d=3$ bond percolation, $\ln\ln m_1\approx180.36$, so
$m_1\approx2^{3.1\cdot10^{78}}$. \qed

\section{Extension, relay and exploration in \texorpdfstring{$\Z^d$}{Z\^{}d}}\label{app:steps}

Throughout, the standing assumptions of Section~\ref{sec:fsc-proof} hold and $q$ is as in
Lemma~\ref{lem:transfer}. Each step names the inequalities it uses and the part
of~\cite{OpenAIZ3} it re-derives.

\subsection{Proof of Lemma~\ref{lem:extension}}\label{app:extension}

An \emph{exterior neighbour} of a rectangle $C$ is a vertex $y\notin C$ adjacent to $C$. It lies
outside $C$ in exactly one coordinate, by exactly one, so it has a unique neighbour $z_y\in C$, and
$y,z_y\in C^{(1)}$.

\emph{Step E1: choice of a layer} (\cite[proof of Lemma~4.1]{OpenAIZ3}; uses $q<p$, (S2), (S3)). For
$m\le j<R$ let $Y_j$ be the set of exterior neighbours of $B^{(j)}$ that $o$ reaches by an open path
in the subgraph of $G$ induced on the vertices outside $B^{(j)}$; $Y_j$ depends only
on the bits internal to that subgraph. Since $o\notin B^{(R)}\supseteq B^{(j)}$, an open path from
$o$ to $B$ has a first vertex in $B^{(j)}$, whose predecessor lies in $Y_j$, and the path enters
through the edge $\{y,z_y\}$. So $\{o\lr B\}\subseteq\{|Y_j|\ge1\}$. Let $\mathrm{Cl}_j$ be the event
that all edges $\{y,z_y\}$, $y\in Y_j$, are closed (bond), or that all sites $z_y$, $y\in Y_j$, are
closed (site). These are at most $|Y_j|$ bits, internal to $B^{(j+1)}\subseteq B^{(R)}\subseteq D$, so
they have parameter $q$, and they do not influence $Y_j$. On $\{1\le |Y_j|<L\}$,
\[
\Pp(\mathrm{Cl}_j\mid\text{bits outside }B^{(j)})\ge(1-q)^{|Y_j|}\ge(1-p)^L=\alpha .
\]
On $\mathrm{Cl}_j$ no open path from $o$ enters $B^{(j)}$; since the exterior neighbours of
$B^{(i)}$, $i<j$, lie in $B^{(i+1)}\subseteq B^{(j)}$, this forces $Y_i=\varnothing$ for all $i<j$. So the events
$\{1\le |Y_j|<L\}\cap\mathrm{Cl}_j$, $m\le j<R$, are pairwise disjoint, and
$\sum_{j=m}^{R-1}\alpha\,\Pp(1\le |Y_j|<L)\le1$. Fix $j\in[m,R)$ with
\[
\Pp(o\lr B,\ |Y_j|<L)\le\Pp(1\le |Y_j|<L)\le\frac{1}{\alpha(R-m)}<\frac\eta4 .
\]
This is the disjoint-closure argument of Grimmett and Marstrand~\cite{GrimmettMarstrand1990}.

\emph{Step E2: splitting the bits.} Let $C=B^{(j)}$, let $\xi$ be the bits internal to $C$, and let
$\zeta$ be the bits internal to the subgraph induced outside $C$; for bonds, the edges between $C$
and its complement form a third family. The three families are independent; $\xi$ and the crossing
edges are internal to $B^{(j+1)}\subseteq D$ and have parameter $q$; and $Y_j$ is $\zeta$-measurable.

\emph{Step E3: seeds and relay quality} (uses~\eqref{eq:Q} and Lemma~\ref{lem:harris}). For an
exterior neighbour $y$ of $C$, let $v_y$ be $z_y$ with each coordinate clamped to the corresponding
interval of $C$ shrunk by $m$ at both ends; this interval is nonempty because $j\ge m$. Then
$U_y:=\Lam_m(v_y)\subseteq C$, $z_y\in U_y$, and $\norm{v_y-y}_\infty\le m+1$. Let
$O_y$ be the event that all bits internal to $U_y$ are open; it is $\xi$-measurable and has
probability $q^{M(m)}$. Let $g_y=\Pp(v_y\lr T\mid\xi)$ and $A_\xi=\{v_y:g_y>1-\tau\}$, both
$\xi$-measurable. Since $v_y\in C\subseteq B^{(R)}$, the hypothesis provides $\ell$ and an
orthant-face $F\subseteq T$ of $\Lam_\ell(v_y)\subseteq D$. The event
$\{\Lam_m(v_y)\lrin{\Lam_\ell(v_y)}F\}$ uses only bits internal to $D$, so by~\eqref{eq:Q} it has
probability greater than $1-\gamma$, and on its intersection with $O_y$ we have $v_y\lr T$, since
$U_y$ is open and connected. By Lemma~\ref{lem:harris},
$\Pp(O_y,\ v_y\nlr T)\le q^{M}-q^{M}(1-\gamma)=q^M\gamma$, and by Markov's inequality
\[
\tau\,\Pp(O_y,\ g_y\le1-\tau)\le\E\bigl[\1_{O_y}(1-g_y)\bigr]=\Pp(O_y,\ v_y\nlr T)\le q^M\gamma .
\]

\emph{Step E4: many entrances} (uses $L=K(8m+5)^d$, $q>p/2$ and (S1)). Given $\zeta$, on
$\{|Y_j|\ge L\}$ choose deterministically $K$ members of $Y_j$ at pairwise sup-distance greater than
$4m+2$; greedy selection works, since each choice excludes at most $(8m+5)^d$ candidates. The centres
$v_y$ are then more than $2m$ apart, so the boxes $U_y$ are disjoint. Call a selected $y$ a
\emph{success} if $O_y$ holds and, for bonds, $\{y,z_y\}$ is open. Then $o$ reaches $y$ outside $C$,
and $y\to z_y\to v_y$ is open (for sites, $y$ is open because it is reached). Given $\zeta$, the
successes are independent Bernoulli variables with parameter $c=q^{M+1}$ (bond) or $c=q^M$ (site),
and $c\ge(p/2)^{M+1}=\rho_0$. If $S$ is their number, Chebyshev's inequality gives
\[
\Pp(S<Kc/2\mid\zeta)\le\frac{4}{Kc}\le\frac{4}{K\rho_0}<\frac\eta4 .
\]

\emph{Step E5: successes with poor relays} (uses (B4)). Let $Z$ be the number of selected successes
with $g_y\le1-\tau$. Given $\zeta$ the selection is fixed, and $\xi$ and the crossing edges keep their
laws, so by Step~E3,
$\Pp(\text{success at }y,\ g_y\le1-\tau\mid\zeta)\le c\gamma/\tau$ (the factor $q$ of the crossing
edge, for bonds, is independent of $\xi$). Hence $\E[Z\mid\zeta]\le Kc\gamma/\tau$ and
$\Pp(Z\ge Kc/2\mid\zeta)\le2\gamma/\tau<\eta/4$. If $S\ge Kc/2>Z$, some success has $v_y\in A_\xi$, so
$o\lr A_\xi$. Integrating over $\zeta$ and adding Step~E1,
\[
\Pp(o\lr B,\ o\nlr A_\xi)\le\frac{1}{\alpha(R-m)}+\frac{4}{K\rho_0}+\frac{2\gamma}{\tau}.
\]

\emph{Step E6: relay to the target} (uses Theorem~\ref{thm:failure} and (B2)). Conditionally on
$\xi$, the set $A_\xi$ is deterministic, the remaining bits are independent (the bits of $\xi$
being fixed to $0$ or $1$), and every $v\in A_\xi$ reaches $T$ with conditional probability greater
than $1-\tau$. Theorem~\ref{thm:failure} with $b=\tau$ gives $\Pp(o\lr A_\xi,\ o\nlr T\mid\xi)\le\tau$
(trivially if $A_\xi=\varnothing$). Splitting on $\{o\lr A_\xi\}$,
\[
\Pp(o\lr B,\ o\nlr T)\le\frac{1}{\alpha(R-m)}+\frac{4}{K\rho_0}+\frac{2\gamma}{\tau}+\tau<\eta,
\]
each term being below $\eta/4$ by (S3), (S1), (B4) and (B2). \qed

\subsection{Proof of Lemma~\ref{lem:relay}}\label{app:relay}

A translation and a signed permutation of the first two coordinates reduce to $c_v=0$ and
$c_x=(20r+1)e_1$, so that $D=[-10r,30r+1]\times[-10r,10r]^{d-1}$. We build rectangles
$P_0=B_v,P_1,\dots,P_{d+10}\subseteq B_x$ and apply Lemma~\ref{lem:extension} with $B=P_i$ and
$T=P_{i+1}$ for each $i<d+10$. Since
$\{o\lr P_0,\ o\nlr P_{d+10}\}\subseteq\bigcup_i\{o\lr P_i,\ o\nlr P_{i+1}\}$, a union bound gives
$(d+10)\eta$. In each step we show $P_i^{(R)}\subseteq D$, so $o\notin P_i^{(R)}$, and exhibit for
every $u\in P_i^{(R)}$ a radius $\ell\in\{2r,2r+1\}$ with $\Lam_\ell(u)\subseteq D$ and an
orthant-face of $\Lam_\ell(u)$ inside $P_{i+1}$. We use $dR<4r$, $(d+10)R+1\le6r$ and
$(d+10)R\le8r$, which follow from (S4).

\emph{Contractions, $t=1,\dots,d$} (\cite[\S5]{OpenAIZ3} has three). Let $P_t$ be centred at $0$
with half-widths $a_{t,h}=2r+tR$ for $h\le t$ and $a_{t,h}=4r+tR$ for $h>t$; then $P_0=B_v$. The
expansion $P_{t-1}^{(R)}$ has half-widths $2r+tR$ for $h<t$ and $4r+tR$ for $h\ge t$. For $u$ in it,
take the orthant-face of $\Lam_{2r}(u)$ normal to coordinate $t$ whose normal sign and transverse
signs all point towards $0$ (either sign where a coordinate of $u$ vanishes). Its normal coordinate
has absolute value $|u_t-2r\operatorname{sgn}u_t|\le\max\{2r,(4r+tR)-2r\}=a_{t,t}$. Each transverse
coordinate lies between $u_h$ and $u_h-2r\operatorname{sgn}u_h$, so has absolute value at most
$\max\{|u_h|,2r\}\le a_{t,h}$. So the face lies in $P_t$. All coordinates of $\Lam_{2r}(u)$ are at most
$4r+tR+2r\le6r+dR<10r$ in absolute value, so $\Lam_{2r}(u)\subseteq D$, and also
$P_{t-1}^{(R)}\subseteq D$. After $d$ steps, $P_d=\Lam_{2r+dR}(0)$.

\emph{Ten translations.} Let $s_i=2r$ for $1\le i\le9$ and $s_{10}=2r+1$, let
$z_i=(s_1+\dots+s_i)e_1$ ($z_0=0$), $w_i=2r+(d+i)R$, and $P_{d+i}=\Lam_{w_i}(z_i)$. Then
$P_{d+i-1}^{(R)}=\Lam_{w_i}(z_{i-1})$. For $u$ in it, take the orthant-face of $\Lam_{s_i}(u)$ with
normal $+e_1$ and transverse signs pointing towards the axis $\R e_1$. Its normal coordinate
$u_1+s_i$ differs from $(z_i)_1$ by $u_1-(z_{i-1})_1\in[-w_i,w_i]$, and its transverse coordinates
have absolute value at most $\max\{w_i,s_i\}=w_i$. So the face lies in $P_{d+i}$. The cube
$\Lam_{s_i}(u)$ has first coordinate in
$[-(2r+(d+10)R)-(2r+1),\ 18r+(2r+(d+10)R)+(2r+1)]$ and transverse coordinates of absolute value at
most $4r+(d+10)R+1$; both ranges lie in those of $D$ because $(d+10)R+1\le6r$ and $(d+10)R\le8r$.

\emph{End.} $z_{10}=(9\cdot2r+2r+1)e_1=c_x$ and $w_{10}=2r+(d+10)R<4r$ by (S4), so
$P_{d+10}\subseteq B_x$. \qed

\subsection{Proof of Proposition~\ref{prop:exploration}}\label{app:exploration}

This re-derives~\cite[\S6]{OpenAIZ3}; only the constant in the bad-vertex bound depends on $d$.

\emph{Setup} (uses~\eqref{eq:Q} at $\ell=10r$ and (B3)). Let $o=0\in Q_0$. Let $\cI$ be the event
that all bits internal to $Q_0$ are open and, for bonds, all edges of the four interfaces
$I_{0,\pm e_1}$, $I_{0,\pm e_2}$ are open. Then $\Pp_q(\cI)>0$; write $\Pp_\cI=\Pp_q(\cdot\mid\cI)$,
under which all other bits are still independent with parameter $q$. The coarse lattice is $\Z^2$
with its nearest-neighbour structure. The root $0$ is declared good, and its four neighbours are
queued with parent $0$. Vertices are processed in first-in-first-out order, with a fixed order of
neighbours, and no vertex is queued twice. For a pending vertex $v$, let $G(v)$ be the graph formed by
the cubes on the chain of parents from $v$ to the root, their internal bits, and the interfaces
between successive cubes of the chain, and no other edges. Let $H_v=\{o\lr B_v\text{ in }G(v)\}$.
We maintain the \emph{promise}
\[
\text{(P)}\qquad\Pp_\cI(H_v\mid\text{revealed history})>1-\delta .
\]
For a neighbour $v$ of the root, consider the orthant-face $F$ of $Q_v$ normal to the coordinate
separating $Q_v$ from $Q_0$ and facing $Q_0$; every vertex of $F$ is adjacent to $Q_0$ (its normal
coordinate is $\pm(10r+1)$ and its transverse coordinates lie in $[-10r,10r]$). By~\eqref{eq:Q} with
$u=c_v$ and $\ell=10r$, $\Pp(\Lam_m(c_v)\lrin{Q_v}F)>1-\gamma$; the bits internal to $Q_v$ are not
affected by $\cI$. On this event $\Lam_m(c_v)\subseteq B_v$ is joined to $o$ through an interface
edge, which is open by $\cI$ for bonds (for sites both endpoints are open). So
$\Pp_\cI(H_v)>1-\gamma>1-\delta$ by (B3).

\emph{Processing.} To process $v$, reveal the bits internal to $Q_v$ and, for bonds, its interface
with its parent; this decides $H_v$. For each neighbour $x$ of $v$ that has never been queued, let
$G'_x$ be $G(v)$ together with $Q_x$, its internal bits and $I_{vx}$, and let
$b_x=\Pp_\cI(o\lr B_x\text{ in }G'_x\mid\text{history after the reveal})$, which is computed but
reveals nothing. Declare $v$ \emph{good} if $H_v$ holds and $b_x>1-\delta$ for every such $x$; then
each such $x$ receives the parent $v$ and is queued. Otherwise $v$ is \emph{bad}.

\begin{lemma}[freshness and persistence;~{\cite[Lemma~6.1]{OpenAIZ3}}]\label{lem:fresh}
Given any finite history of positive probability, the unrevealed bits are independent with
parameter $q$ under $\Pp_\cI$. Every pending vertex satisfies \textup{(P)}.
\end{lemma}

\begin{proof}
Each step reveals a set of bits chosen as a function of previously revealed values, which gives the
first claim. When $x$ receives the parent $v$, $G(x)=G'_x$ and (P) holds for $x$ by the rule for
goodness. Until $x$ is processed, its unrevealed bits (those internal to $Q_x$ and, for bonds,
$I_{vx}$) are revealed by no other step: the cubes are disjoint, a step reveals only its own parent
interface, distinct parent links use distinct interfaces, and pending vertices have no children. So
$\Pp_\cI(H_x\mid\text{history})$ does not change and (P) persists.
\end{proof}

\begin{lemma}[uniform bad bound;~{\cite[Lemma~6.2]{OpenAIZ3}}]\label{lem:bad}
Let $\cF$ be the history just before $v$ is processed. Then
$\Pp_\cI(v\text{ is bad}\mid\cF)\le\delta+4(d+10)\eta/\delta<f$.
\end{lemma}

\begin{proof}
Let $x$ be a neighbour of $v$ that has never been queued, and $D=Q_v\cup Q_x$. Every bit internal to
$D$ is unrevealed: $v$ is pending, $x$ was never queued, and $I_{vx}$ is neither a revealed parent
interface nor a root interface, as neither $v$ nor $x$ is the root. By Lemma~\ref{lem:fresh} these
bits are independent with parameter $q$ given $\cF$; the other bits of $G'_x$ are fixed or fresh and
independent. $G'_x$ contains every edge internal to $D$, and $o\in Q_0$ lies outside $D$. By
Lemma~\ref{lem:relay}, $\Pp_\cI(o\lr B_v\text{ in }G'_x,\ o\nlr B_x\text{ in }G'_x\mid\cF)\le(d+10)\eta$,
and $H_v\subseteq\{o\lr B_v\text{ in }G'_x\}$. Let $\cF^+$ be the history after the reveal; $H_v$ is
$\cF^+$-measurable and $b_x=\Pp_\cI(o\lr B_x\text{ in }G'_x\mid\cF^+)$, so the tower property gives
$\E_\cI[\1_{H_v}(1-b_x)\mid\cF]\le(d+10)\eta$ and hence
$\Pp_\cI(H_v,\ b_x\le1-\delta\mid\cF)\le(d+10)\eta/\delta$. With (P) and at most four neighbours,
$\Pp_\cI(v\text{ bad}\mid\cF)\le\delta+4(d+10)\eta/\delta$, which is less than $f$ by (B1).
\end{proof}

\begin{lemma}[bad sets;~{\cite[Lemma~6.3]{OpenAIZ3}}]\label{lem:badset}
For every deterministic set $S$ of $k$ distinct coarse vertices,
$\Pp_\cI(\text{every vertex of }S\text{ is processed and bad})\le f^k$.
\end{lemma}

\begin{proof}
Let $T_j$ be the time at which the $j$-th member of $S$ is processed, and $E_j$ the event that
$T_j<\infty$ and the first $j$ processed members of $S$ are bad. The event
$\{T_j=t\}\cap E_{j-1}$ is determined by the history before the reveal at time $t$, so
Lemma~\ref{lem:bad} gives $\Pp_\cI(E_j)\le f\,\Pp_\cI(E_{j-1})$.
\end{proof}

\emph{Completion} (uses Lemma~\ref{lem:contours} and (B0)). Let $X$ be the set of good coarse
vertices; it contains $0$. If $X$ is finite, the queue empties after finitely many steps, and every
coarse vertex outside $X$ adjacent to $X$ has been processed and declared bad. By
Lemma~\ref{lem:contours}, the boundary of $X$ contains a cycle in some $\mathcal C_n$, with
$k\ge n/7$ crossed edges with pairwise disjoint endpoints, each of which has a bad endpoint outside
$X$. Over the $2^k$ choices of one endpoint per edge, Lemma~\ref{lem:badset} gives at most
$(2f)^k\le(2f)^{n/7}$ for each cycle, so
\[
\Pp_\cI(|X|<\infty)\le\sum_{n\ge1}2n3^n(2f)^{n/7}<1
\]
by (B0). With positive $\Pp_\cI$-probability infinitely many vertices are good; each good $v\ne0$
satisfies $H_v$, and the boxes $B_v$ are disjoint, so the cluster of $o$ is infinite. Therefore
$\theta(q)\ge\Pp_q(\cI)\,\Pp_\cI(|X|=\infty)>0$. \qed

{\small\raggedright

}

\end{document}